\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,fancyhdr,needspace}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,62,83}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Finding several excellent elements in a bounded number of rounds},
  pdfauthor={Wei Wang},pdfsubject={Combinatorial search and group testing},
  bookmarksnumbered=true]{hyperref}
\setlist[enumerate]{leftmargin=1.9em,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.55em,itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Finding several excellent elements\\[3pt]
   in a bounded number of rounds\par}
  \vspace{10pt}
  {\large Wei Wang\par}
  \vspace{2pt}
  {\small Zhejiang University \enspace\textperiodcentered\enspace
   \href{mailto:frozen2863@zju.edu.cn}{\nolinkurl{frozen2863@zju.edu.cn}}\par}
  \vspace{3pt}
  {\small 1 January 2027\par}
\end{center}
\vspace{1pt}
\begin{abstract}
An arbitrary subset of an \(n\)-element set is marked. A query asks whether
a specified subset contains a marked element. In each of \(r\) rounds
we choose all queries before receiving any answers from that round.
A deterministic strategy must exhibit \(d\) distinct marked elements
or certify that fewer exist. For fixed \(r\ge2\) and \(1\le d=o(n)\),
we prove that the minimum worst-case total number of queries is
asymptotic to
\[
                 r\left(\binom{r+d-2}{r-1}n\right)^{1/r}.
\]
The minimum worst-case batch size is asymptotic to this expression
divided by \(r\). This determines the leading coefficient asked for by
Gerbner and Vizer in their 2016 preprint. The lower bound uses a weighted
sum of minimum union sizes along a single answer history. The upper bound
allocates queries according to how many marks each block may need to supply.
We also give an exact product criterion for finding one mark and characterize
equality in a two-round capacity bound.
\end{abstract}


\section{The problem and the results}\label{sec:intro}

Let \([n]=\{1,\dots,n\}\) and let \(E\subseteq[n]\) be unknown. Following
Katona~\cite{kat}, we call the elements of \(E\) \emph{excellent}, or marked.
The answer to a query \(Q\subseteq[n]\) is \(\one_{\{Q\cap E\ne\varnothing\}}\).
We call a set with answer one \emph{positive}. The sets queried in a round
may overlap arbitrarily. The entire batch is chosen using only answers from
earlier rounds. A deterministic strategy must work for every \(E\), including
the empty set. If \(|E|\ge d\), it must exhibit \(d\) distinct members of \(E\).
Otherwise it must report \(|E|<d\). In particular \(d\) is a request, with
no upper bound imposed on \(|E|\).

For a strategy \(\mathcal A\) let \(k_i(E)\) be the number of queries it
asks in round \(i\) on input \(E\). Pad a short run with empty batches. Write
\[
 M_{r,d}(n)=\min_{\mathcal A}\max_{E\subseteq[n]}\sum_{i=1}^r k_i(E),
 \qquad
 K_{r,d}(n)=\min_{\mathcal A}\max_{\substack{E\subseteq[n]\\1\le i\le r}} k_i(E).
\]
We minimize over correct strategies in each definition. In particular
\(M_{r,d}(n)\le rK_{r,d}(n)\), even when different strategies attain the two
minima. We count queries only, without bounding computation between rounds.

\subsection{The leading term}

Katona~\cite[Theorem~3.9]{kat} determined the two-round complexity for
\(d=1\) and conjectured the leading term \(rn^{1/r}\) for fixed \(r\).
Gerbner and Vizer~\cite[Theorem~1]{gv} established this conjecture. They
also considered the present task under the notation \(P(n,?,d,r)\).
For \(d\ge2\) their Theorem~2 gives, to leading order for fixed \(r,d\),
\begin{equation}\label{eq:old}
 r(dn)^{1/r}-O_{r,d}(1)\ \le\ M_{r,d}(n)\
 \le\ r(d^{\,r-1}n)^{1/r}+O_{r,d}(1).
\end{equation}
All references to their statements and questions follow the 2016 preprint
in~\cite{gv}. The first question on its p.~13 asks for matching leading
coefficients. The second asks about growing parameters.

For \(s,a\ge1\) set
\begin{equation}\label{eq:W}
 W_{s,a}=\binom{s+a-2}{s-1},\qquad
 p=(W_{r,d}n)^{1/r},\quad P=\lceil p\rceil,\quad L=\log(en/d),
\end{equation}
where \(\log\) denotes the natural logarithm. We suppress \(r,d,n\) in
\(M,K\) when they are clear.

\begin{theorem}\label{th:main}
There is an absolute constant \(C\) such that for all \(r\ge2\) and
\(1\le d\le n\),
\begin{equation}\label{eq:main}
 (W_{r,d}(n+1))^{1/r}-d
 \ \le\ \frac Mr\ \le\ K\
 \le\ P+d+C\min\{d^2L,\sqrt{rPdL}\}.
\end{equation}
One may take \(C=16\). For fixed \(r\ge2\) and every sequence
\(1\le d=o(n)\), it follows that
\[
                    M\sim rp,\qquad K\sim p.
\]
For fixed \(r,d\) the error in each of these leading terms is \(O_{r,d}(\log n)\).
\end{theorem}

The coefficient \(W_{r,d}\) counts weakly increasing words of length \(r-1\)
over an alphabet of size \(d\). For \(r\ge3\) and \(d\ge2\) these include
the \(d\) constant words and some nonconstant words, and exclude every
word with a descent. Thus \(d<W_{r,d}<d^{r-1}\). This improves both leading
bounds in~\eqref{eq:old} for those fixed parameters. In two rounds
\(W_{2,d}=d\) and the leading bounds already agree.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
 & \multicolumn{3}{c}{Coefficient \(c\) in \(r(cn)^{1/r}\)}\\
\cmidrule(lr){2-4}
\((r,d)\)& Lower in~\eqref{eq:old}& Theorem~\ref{th:main}& Upper in~\eqref{eq:old}\\
\midrule
\((2,3)\)& 3&3&3\\
\((3,2)\)& 2&3&4\\
\((3,3)\)& 3&6&9\\
\((4,2)\)& 2&4&8\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A finite statement for two rounds}

For nonnegative integers \(k,m\), let \(N_d(k,m)\) be the largest \(n\)
for which \(k\) first-round queries and at most \(m\) second-round queries
on every branch suffice. We allow empty queries and \(n<d\).

\begin{theorem}\label{th:two}
Let \(d\ge1\), \(T=1+\lfloor m/d\rfloor\) and \(H=k-d+1\). Then
\begin{equation}\label{eq:cap}
             N_d(k,m)\le \max\{d-1,\ k+m,\ m+HT\}.
\end{equation}
Equality holds if and only if \(HT\le k\) or \(m\ge(d-1)T\).
In particular the bound is exact for all \(k,m\) when \(d\le2\).
\end{theorem}

The bound describes the saving from allowing a second round. For example,
\(N_2(6,4)=19\). Query six disjoint triples, leaving one point aside. If two
or more triples are positive, take two of them and query two points in each.
In either triple, two negative answers force the third point to be marked.
If at most one triple is positive, query all remaining candidates. There
are at most four, including the point set aside. By~\eqref{eq:cap}, nine
queries in total accommodate at most sixteen points, so \(M_{2,2}(19)=10\).

\subsection{Why three rounds cost less than equal subdivision suggests}

Consider \(r=3,d=2\). Divide the points into at most \(P\) nearly equal
blocks and query them. Suppose two positive blocks \(A,B\) have been kept.
A strategy that reserves half of the final batch for each block would split
both into rows of length about \(P/2\). Instead give \(A\) rows of length
at most \(\lfloor P/2\rfloor\) and \(B\) rows of length at most \(P\).
Ask all row queries in round two.

The same batch contains a short code on \(A\). Assign different binary
words of the same positive weight to the positions within a row, reusing the
words across rows. One query per bit tests the union of the corresponding
positions. For instance, concatenating the binary index and its complement
uses \(O(\log P)\) bits. If two rows of \(A\) are positive, inspect both in
round three. If only one is positive, the bit answers give the union of the
supports of the marked words in that row. A larger weight guarantees two
marks in the row, so inspect it. The original weight identifies a unique
mark, freeing the last batch for one positive row of \(B\). With only one
positive first-round block, use the shorter rows and inspect up to two
positive rows. With none, report insufficiency.

For large \(P\) with \(n=O(P^3)\), the row queries in the two-block case
cost at most
\[
                   \frac{2n}{P^2}+\frac{n}{P^2}+O(1).
\]
Balancing this with \(P\) gives \(P^3\sim3n\). The two contributions reflect
the fact that the second block need supply only one point if the first
supplies exactly one. The lower bound must also handle strategies that mix
\(A\) and \(B\) in the same query.

\paragraph{Relation to other work.}
Partial identification also arises in group testing. Bshouty and
Haddad-Zaknoon~\cite{bh} study finding some defective items under several
information and adaptivity assumptions. Bshouty~\cite{bs} treats randomized
nonadaptive tests with a constant success probability for each input.
Here a deterministic strategy must succeed on every input, including those
with fewer than \(d\) marks. Our lower bound builds on the positive sets, union sizes and last
round arguments in~\cite[Lemmas~8 and~11, Claim~13]{gv}. We restrict the
unions to index sets admitting distinct representatives and combine several
union sizes with weights. For the upper bound we use a standard list-disjunct
matrix~\cite{cn} in conjunction with unequal subdivision.

Section~\ref{sec:last} reduces the last round to singleton queries.
Sections~\ref{sec:lower} and~\ref{sec:upper} prove Theorem~\ref{th:main}.
Section~\ref{sec:cost} also gives a sufficient condition for the same
asymptotics when the number of rounds grows.
Section~\ref{sec:two} uses only the last-round reduction to prove
Theorem~\ref{th:two}.

\section{The last round}\label{sec:last}

A feasible history leaves a ground set \(U\) after deleting every point
covered by a negative query. Restrict each earlier positive query to \(U\)
and keep the resulting nonempty sets as an indexed family \(\HH=(H_i)_{i\in I}\).
The possible inputs are exactly
\[
              \EE(U,\HH)=\{E\subseteq U:E\cap H_i\ne\varnothing
                                \text{ for every }i\in I\}.
\]
In particular \(U\) is feasible, and supersets within \(U\) of feasible
inputs are feasible. We call \((U,\HH)\) a state and also use it for
subproblems in which some marks have been fixed and removed. The remaining
request is denoted by \(a\). An input is always interpreted relative to
the current ground set.

\Needspace{8\baselineskip}
\begin{lemma}[Singleton replacement]\label{lem:peel}
If one final batch of \(k\) queries suffices in a state for request \(a\),
some batch of at most \(k\) singleton queries suffices for the same request.
\end{lemma}
\begin{proof}
Restrict the proposed queries to \(U\). Start with \(D=\varnothing\).
Whenever a query has exactly one element outside \(D\), put that element
in \(D\). Each query contributes at most once, so \(|D|\le k\). At termination
each proposed query meets \(R=U\setminus D\) in zero or at least two points.

Ask the singletons of \(D\). Let \(Y\subseteq D\) be the marked points
reported by a feasible answer. The largest compatible input is \(Y\cup R\).
If its size is less than \(a\), report insufficiency. Otherwise simulate
the original batch on this largest input. For every point \(x\in R\) that
the strategy outputs, some old positive set must satisfy
\begin{equation}\label{eq:forced}
                    H_i\cap Y=\varnothing,\qquad H_i\cap R=\{x\}.
\end{equation}
Indeed, in the absence of such a set one could delete \(x\) from \(Y\cup R\)
while preserving feasibility and every answer to the original batch.
Its output would then be wrong. Condition~\eqref{eq:forced} forces \(x\)
on every input giving the singleton answers. Thus the simulated output
works on all these inputs.
\end{proof}

The singleton answers suffice for a valid output even if they do not
determine all the original answers. For an empty history, a single batch
requires \(n\) queries whenever \(1\le d\le n\). Otherwise, after replacement,
choose an unqueried \(x\) and a set of \(d-1\) other points. Adding \(x\)
to this set changes the required decision without changing the answers.

An index set \(J\subseteq I\) \emph{admits distinct representatives} if
there are pairwise distinct \(x_i\in H_i\) for \(i\in J\). For \(j\ge1\) put
\begin{equation}\label{eq:b}
 b_j=\min\left(\{|U|+1\}\cup
 \left\{\left|\bigcup_{i\in J}H_i\right|:
   |J|=j,\ J\text{ admits distinct representatives}\right\}\right).
\end{equation}
The value \(|U|+1\) handles missing families. Repeated queries have distinct
indices. Two copies of \(\{x,y\}\) admit distinct representatives, although
the input \(\{x\}\) can make both positive. Representatives are used for
counting and do not certify actual marks.

We use the following simple fact twice. In the incidence graph of a family
of nonempty sets and their points, the points covered by any maximal
matching meet every set. A missed set would be unmatched and all its points
would also be unmatched, so one could add an edge.

\begin{lemma}[Terminal bound]\label{lem:terminal}
If a final batch of \(k\) queries suffices for request \(a\), then
\(b_a\le k+a\).
\end{lemma}
\begin{proof}
When \(|U|<k+a\), use \(|U|+1\) in~\eqref{eq:b}. Otherwise take a
sufficient singleton batch on \(D\) as in Lemma~\ref{lem:peel}.
Now \(|R|\ge a\). Let \(G\) index those \(H_i\) meeting \(R\) in at most
one point.

Every set meeting all \(H_i\) for \(i\in G\) has at least \(a\) points.
Suppose \(Z\) were a smaller such set. With \(Y=Z\cap D\), the input
\(Y\cup R\) is feasible and has size at least \(a\). Every marked point
of \(D\) lies in \(Z\). If \(x\in R\) is forced by the singleton answers,
then~\eqref{eq:forced} holds, since otherwise \(x\) could be deleted.
Its witnessing set belongs to \(G\), so \(x\in Z\) as well.
Fewer than \(a\) points are forced, a contradiction.

By the incidence graph observation there is a matching of size at least
\(a\) for the family indexed by \(G\). Take any \(a\) matched indices.
Their sets use at most \(|D|\) points of \(D\) and at most \(a\) of \(R\).
\end{proof}

\Needspace{11\baselineskip}
\section{A lower bound on a single history}\label{sec:lower}

With \(t\) rounds left and request \(a\), define
\begin{equation}\label{eq:weights}
 w_{1,a,j}=\one_{\{j=a\}},\quad
 w_{t,a,j}=\binom{a-j+t-2}{t-2}\quad(t\ge2),\qquad
 \Psi_{t,a}(U,\HH)=\sum_{j=1}^a w_{t,a,j} b_j.
\end{equation}
The terminal bound uses only \(b_a\). One step earlier, bounds
\(b'_j\ge jh\) on the new state would give
\(\sum_j w_{t-1,a,j}b'_j\ge h\sum_j j w_{t-1,a,j}\).
This suggests giving \(b_i\) the total weight of all indices \(j\ge i\)
one round later. Indeed, Pascal's identity gives, for \(t\ge2\),
\begin{align}
 w_{t,a,i}&=\sum_{j=i}^a w_{t-1,a,j},&
 \sum_{i=1}^a w_{t,a,i}&=\sum_{j=1}^a j w_{t-1,a,j}=W_{t,a}.
 \label{eq:tail}
\end{align}
We also have \(w_{t,a,i+\ell}=w_{t,a-\ell,i}\) for
\(0\le\ell<a\) and \(1\le i\le a-\ell\). For example, for request three,
the weight vectors for one, two and three remaining rounds are
\((0,0,1),(1,1,1),(3,2,1)\).

\begin{lemma}[One batch]\label{lem:step}
Let \(t\ge2\) and fix a batch of \(k\) queries in a state \((U,\HH)\)
with request \(a\ge1\). There are a single answer vector, a state
\((U',\HH')\), an integer \(1\le a'\le a\), and a set
\(Z_*\subseteq U\setminus U'\) of \(a-a'\) marks such that
every feasible \(E'\) of the new state lifts to the feasible input
\(E'\cup Z_*\) giving this vector, and
\begin{equation}\label{eq:step}
       \Psi_{t-1,a'}(U',\HH')\ \ge\
       \frac{\Psi_{t,a}(U,\HH)}{k+a}.
\end{equation}
\end{lemma}
\begin{proof}
Fix \(t\) and induct on \(k+a\), keeping the current batch fixed throughout
the induction. Put
\[
        T_0=\frac{\Psi_{t,a}}{k+a},\qquad
        h=\frac{T_0}{W_{t,a}}.
\]
Since each \(b_j\le |U|+1\), we have \(|U|+1\ge(k+a)h\).
Empty queries receive negative answers. Consider the indexed family
consisting of the old sets and the new nonempty queries.

\smallskip\noindent
\emph{Large unions.}
Suppose for every \(j\le a\) each \(j\)-member subfamily admitting distinct
representatives has union of size at least \(jh\). Answer all new nonempty
queries positively. This is feasible on input \(U\). In the resulting
state \(b'_j\ge jh\), including when the minimum uses \(|U|+1\).
Equation~\eqref{eq:tail} gives \(\Psi_{t-1,a}\ge hW_{t,a}=T_0\).
Here \(a'=a\) and \(Z_*=\varnothing\). This case includes the initial
induction case \(k=0,a=1\).

\smallskip\noindent
\emph{A small union.}
Otherwise choose \(j\) such indices with distinct representatives whose union
\(S\) has \(|S|<jh\). Say \(c\) indices are new. Take a maximum incidence
matching between the points of \(S\) and \emph{all} old sets contained in
\(S\). Let \(\ell\) be its size and \(Z\) the set of its matched points.
The old indices in the chosen subfamily give \(\ell\ge j-c\).
Moreover \(\ell<a\). Otherwise \(b_i\le |S|\) for \(1\le i\le a\), whence
\[
 \Psi_{t,a}\le W_{t,a}|S|<jT_0\le(k+a)T_0=\Psi_{t,a}.
\]

Fix exactly \(Z\) as the marked points of \(S\). Every old set contained
in \(S\) is hit, by the incidence graph observation. Discard the old sets
met by \(Z\) and remove \(S\) from every other old set. The surviving
sets are nonempty and define a state on \(\widetilde U=U\setminus S\)
with request \(a-\ell\). The \(c\) chosen new queries are settled, as are
all other queries meeting \(Z\). Restrict the remaining \(k'\le k-c\)
queries to \(\widetilde U\).

For \(1\le i\le a-\ell\) we claim
\begin{equation}\label{eq:shift}
                   \widetilde b_i\ge b_{i+\ell}-|S|.
\end{equation}
The fallback value is \(|U|+1-|S|\), which satisfies the claim.
Otherwise combine the \(i\) surviving sets realizing the minimum with
the \(\ell\) matched old sets. Their indices are disjoint, and their
representatives lie on opposite sides of \(S\). Restoring deleted points
enlarges the union by at most \(|S|\), proving~\eqref{eq:shift}.

For \(i\le\ell\) we have \(b_i\le |S|\). Using the shift of weights and
\eqref{eq:shift} gives
\begin{align*}
  \widetilde\Psi_{t,a-\ell}
  &\ge \sum_{i=\ell+1}^{a} w_{t,a,i}(b_i-|S|)\\
  &\ge \Psi_{t,a}-W_{t,a}|S|
   >(k+a-j)T_0\ \ge\ (k'+a-\ell)T_0.
\end{align*}
As \(c+\ell\ge j\ge1\), the induction parameter has decreased. Apply
the induction hypothesis to the remaining queries of this same batch.
The resulting potential is at least \(T_0\). Adjoin \(Z\) to the marks
fixed in the recursive call. This gives \(Z_*\) and the claimed lifting
property, with no intervening choice of queries.
\end{proof}

\begin{proposition}\label{prop:path}
Every correct strategy admits a single input \(E\) on which
\begin{equation}\label{eq:path}
          W_{r,d}(n+1)\le\prod_{i=1}^r(k_i(E)+d).
\end{equation}
\end{proposition}
\begin{proof}
Initially each \(b_j=n+1\). Apply Lemma~\ref{lem:step} at every round
except the last. A continuation on the original input solves the reduced
task on the lifted subfamily. Indeed, any \(a\) reported marks include
at least \(a'\) outside the fixed set, and insufficiency is preserved in
both directions. In future batches, replace a query meeting a fixed mark
by a dummy empty query and pass a positive answer to the original strategy.
Restrict all other queries to the new ground set. This simulation preserves
each batch size. Each request is at most \(d\). Multiply~\eqref{eq:step} along the
chosen history and apply Lemma~\ref{lem:terminal} to the last batch, where
\(\Psi_{1,a}=b_a\). Lifting any feasible final input in reverse order gives
one input realizing all the chosen answers and hence all these batch sizes.
\end{proof}

The arithmetic--geometric mean inequality applied to~\eqref{eq:path} gives
the lower bound in~\eqref{eq:main}. This use of a common input is essential
when batch sizes depend on previous answers.

\begin{corollary}[One mark]\label{cor:one}
With a prescribed sequence of batch limits \(q_1,\ldots,q_r\), finding
one mark or certifying emptiness is possible if and only if
\(n+1\le\prod_i(q_i+1)\). Thus \(K_{r,1}(n)=\ceil{(n+1)^{1/r}}-1\).
For \(T=ru+v\), \(0\le v<r\), we have
\[
           M_{r,1}(n)\le T
        \quad\Longleftrightarrow\quad
           n+1\le (u+1)^{r-v}(u+2)^v .
\]
\end{corollary}
\begin{proof}
Necessity follows from~\eqref{eq:path}. For sufficiency keep either a
known positive set or a set of all remaining possible points with no
promise of positivity. Their respective capacities with no queries left
are one and zero. If the product of the later factors is \(D\), a known
positive set of size at most \((q_i+1)D\) can be split into \(q_i+1\)
parts of size at most \(D\). Ask all but the last, retaining a positive
part or the last part if all tests are negative. Without the promise,
do the same with at most \(D-1\) points in the last part. All-negative
answers then leave a set of at most \(D-1\) possible points. This proves
sufficiency by induction. Under a total limit, moving a unit from the
larger to the smaller of two factors differing by at least two increases
their product. The balanced product bounds every path and is attained
with prescribed limits.
\end{proof}

\Needspace{15\baselineskip}
\section{The upper bound}\label{sec:upper}

We first prove the auxiliary list bound we need. It is a standard
list-disjunct construction. In the convention of
Cheraghchi and Nakos~\cite[Definition~2.3]{cn}, the separating condition
below uses parameters \(h,h-1\) for \(h\ge2\). We include the argument to
fix the list threshold precisely.

\begin{lemma}[Short candidate lists]\label{lem:list}
On \(N\) points, fix an integer \(h\ge1\). There is a predetermined
family of queries with the following property. Delete every point in a
negative query. All marks remain, and if at least \(2h\) points remain
then at least \(h\) are marked. No queries are needed when \(N<2h\).
Otherwise \(O(h\log(eN/h))\) queries suffice with an absolute constant.
\end{lemma}
\begin{proof}
For \(N\ge2h\) require, for every ordered pair of disjoint \(h\)-sets
\(A,B\), a query avoiding \(A\) and meeting \(B\). Include each point
independently with probability \(1/h\) for \(h\ge2\), and \(1/2\) for \(h=1\).
One trial succeeds for a given pair with probability \(v(1-v)\), where
\(v=(1-1/h)^h\in[1/4,1/e]\) for \(h\ge2\), and \(v=1/2\) otherwise.
This probability is at least \(3/16\). There are at most
\((eN/h)^{2h}\) pairs. With \(q=\ceil{12h\log(eN/h)}\) independent
trials, the probability of missing some pair is at most
\[
 (eN/h)^{2h}(1-3/16)^q
 \le (eN/h)^{2h}\exp(-3q/16)
 \le (eN/h)^{-h/4}<1 .
\]
Fix one successful family before play.

If fewer than \(h\) marks exist but at least \(2h\) candidates survive,
choose \(h\) unmarked survivors for \(B\) and extend the set of all marks
to an \(h\)-set \(A\) avoiding \(B\). A separating query would be negative
and delete a member of \(B\), a contradiction.
\end{proof}

\subsection{Subdivision and choice of a group}\label{sec:split}

The construction satisfies the stronger requirement of returning every
mark when fewer than the requested number exist. All ordering and
tie-breaking choices can be fixed in advance.

In the first round, partition the ground set as evenly as possible into
at most \(P\) nonempty blocks and query them all. Keep the first \(d\)
positive blocks, or all positive blocks if there are fewer.
Their sizes are at most
\(\ceil{n/P}\le\ceil{P^{r-1}/W_{r,d}}\).
If any positive block is discarded, at least \(d\) marks are retained.

A recursive task with \(s\) rounds left and request \(a\le d\) has a list of
at most \(a\) disjoint positive blocks, each of size at most
\begin{equation}\label{eq:size}
                            \ceil{P^s/W_{s+1,a}} .
\end{equation}
The task concerns the union of its own blocks. An empty list returns the
empty set. For \(s=1\) ask all their singletons. Since \(W_{2,a}=a\), this
costs at most \(a\ceil{P/a}\le P+a\).

For \(s\ge2\), order the blocks and group consecutive blocks in groups
of \(g\ge1\), allowing the last group to be shorter. We give the choice
of \(g\) below. For each group let \(i\) be the position of its first
block in the entire list and put \(h=a-i+1\).

\begin{enumerate}[label=\textnormal{(\roman*)}]
\item \emph{Prepare one batch.} Split each block in this group separately
as evenly as possible into
\begin{equation}\label{eq:split}
                   B_i=\ceil{\frac{P W_{s,h}}{W_{s+1,a}}}
\end{equation}
children and query every nonempty child. For every group except the last,
also ask the queries of Lemma~\ref{lem:list} on the union of the group with
parameter \(h\). All groups submit both kinds of queries before any
answers arrive. Using \(\ceil{\ceil{x}/b}=\ceil{x/b}\) for positive
integers \(b\), each child has size at most
\[
             \ceil{\frac{P^s}{W_{s+1,a}B_i}}
                    \le \ceil{\frac{P^{s-1}}{W_{s,h}}}.
\]

\item \emph{Use the answers.} Select the first nonfinal group whose list
from Lemma~\ref{lem:list} has at least \(2h\) survivors, using its own \(h\).
If there is none, select the last group. In the selected group keep up to
its first \(h\) positive children, retaining all if fewer. These children
form the next task with \(s-1\) rounds left and request \(h\).
Discard all groups after the selected one.

\item \emph{Finish the earlier groups.} In the very next round query all
survivors of all earlier groups individually, alongside the first batch
of the next task. At the end combine these marks with the output of
the task and return up to \(a\) marks, reporting insufficiency if needed.
\end{enumerate}

If the selected group starts at \(i\), the earlier lists retain every mark
in \(i-1\) disjoint positive blocks. Scanning them recovers at least \(i-1\)
marks. If the selected group contains at least \(h=a-i+1\) marks, its
retained children do too. Indeed, we retained either \(h\) positive
children or all positive children. The recursive task then supplies the
remaining \(h\) marks by induction. If the group contains fewer, it must
be last by Lemma~\ref{lem:list}. All its positive children were retained,
so induction recovers every mark in the entire task in this case.

Only one task continues. Its next batch is independent of the accompanying
singleton answers. Each short list is scanned once, in the next round.

\subsection{Cost of a batch}\label{sec:cost}

The unrounded costs telescope by the identity
\begin{equation}\label{eq:sum}
       \sum_{i=1}^a W_{s,a-i+1}=W_{s+1,a}.
\end{equation}
First account for the lists. By the proof of Lemma~\ref{lem:list}, preparing a list
costs at most \(12dL+1\) queries, since \(N\le n\), \(h\le d\) and
\(x\log(en/x)\) is nondecreasing on \([1,n]\). Scanning a short list
costs at most \(2d-1\) queries. If at most \(b\) lists are prepared
and at most \(b\) lists from the preceding round are scanned, the
combined cost is at most
\[
            b(12dL+1)+b(2d-1)\le14bdL.
\]
For \(g=1\), equation~\eqref{eq:sum} bounds the subdivision cost by
\(P+d\), including rounding. Taking \(b=d\) gives
\(K\le P+d+14d^2L\).

For growing \(d\), group the terms \(W_{s,a},W_{s,a-1},\ldots,W_{s,1}\)
consecutively, stopping at the actual number of blocks.
Replacing each term in a group by its first term increases the
sum by at most \(g-1\) times the difference of the first and last terms
in that group. These differences sum to at most \(W_{s,a}\).
By~\eqref{eq:split} and~\eqref{eq:sum}, the subdivision cost is at most
\begin{equation}\label{eq:group}
 P\left(1+(g-1)\frac{W_{s,a}}{W_{s+1,a}}\right)+a
       =P\left(1+(g-1)\frac{s}{s+a-1}\right)+a.
\end{equation}
For a common \(\eta>0\) use \(g=\max\{1,\lfloor\eta a\rfloor\}\)
at request \(a\). Then \(g-1\le\eta a\) and there are fewer than
\(a/g\le2/\eta\) nonfinal groups. This also bounds the number of earlier
lists arriving from the preceding round, where \(a\) might have been
different. Thus we may take \(b=2/\eta\) for both costs. Since
\(s\le r\) and \(a/(s+a-1)\le1\), equation~\eqref{eq:group} gives
\[
                K\le P+d+rP\eta+28dL/\eta .
\]
Taking \(\eta=2\sqrt{dL/(rP)}\) gives \(K\le P+d+16\sqrt{rPdL}\).
Choosing the better of the two strategies proves~\eqref{eq:main} with
\(C=16\). We do not claim that this constant is optimal.

For fixed \(r,d\), the first error bound and \(p\le P<p+1\) give
the claimed logarithmic errors. More generally, the two asymptotic
equivalences hold even for varying \(r\) and \(d\) whenever
\(rdL=o(p)\). Indeed, then \(d=o(p)\), \(P/p\to1\) and
\(\sqrt{rPdL}=o(p)\), so the bounds in~\eqref{eq:main} suffice.
For fixed \(r\) and \(x=n/d\to\infty\), the estimate
\(W_{r,d}\ge d^{r-1}/(r-1)!\) gives \(p/d\ge x^{1/r}/r\), hence
\[
             \frac{rdL}{p}\le r^2\frac{\log(ex)}{x^{1/r}}\longrightarrow0 .
\]
This completes the proof of Theorem~\ref{th:main}.

\Needspace{13\baselineskip}
\section{Two rounds with integer budgets}\label{sec:two}

This section proves Theorem~\ref{th:two}. We keep \(T=1+\lfloor m/d\rfloor\)
and \(H=k-d+1\). A point left out of all first-round queries is allowed
to be marked. This freedom accounts for the term \(m-(d-1)T\) in the
construction.

\subsection{Strategies and a restriction on the first batch}

The capacities \(d-1\) and \(k+m\) follow by always reporting insufficiency
on a smaller universe and by testing points individually, respectively.
If \(HT>k\) and \(u=m-(d-1)T\ge0\), query \(k\) disjoint \(T\)-sets and
leave \(u\) further points aside. With at least \(d\) positive sets, choose
\(d\) of them and inspect all but one point in each, using
\(d(T-1)\le m\) queries. With fewer, at most \((d-1)T+u=m\) points
remain possible. This gives \(kT+u=m+HT\).

For the converse, fix a successful strategy. At a state \((U,\HH)\)
after round one let \(D\) be a sufficient final singleton batch, identified
with its set of points. Lemma~\ref{lem:peel} gives \(|D|\le m\).
If \(|U|\ge d\), then for every feasible \(Z\) of size at most \(d-1\),
\begin{equation}\label{eq:small}
                        U\setminus D\subseteq Z.
\end{equation}
Indeed, if \(x\in U\setminus(D\cup Z)\), extend \(Z\) to a \((d-1)\)-set
in \(U\setminus\{x\}\). This set and the set obtained by adding \(x\)
are both feasible, give the same singleton answers and require different
decisions.

\begin{lemma}\label{lem:refill}
Assume \(m\ge d-1\) and none of the original first-round queries
\(Q_1,\ldots,Q_k\) is a singleton. Choose \(J\subseteq[k]\) and
\(Z_0\subseteq[n]\) with \(k-|J|+|Z_0|\le d-1\). Then
\begin{equation}\label{eq:refill}
         n\le m+|Z_0|+
                \left|\bigcup_{\substack{j\in J\\ Q_j\cap Z_0=\varnothing}}Q_j\right|.
\end{equation}
\end{lemma}
\begin{proof}
Write \(V(Z)=\bigcup_{j\in J:\,Q_j\cap Z=\varnothing} Q_j\).
Starting with \(Z=Z_0\), whenever an unprocessed query outside \(J\)
meets \(V(Z)\), add a point of the intersection to \(Z\) and mark that
query processed. Each step decreases \(|V(Z)|\) by at least one, since
the added point leaves the union. At termination, after \(b\) steps,
write \(V=V(Z)\). Then \(|V|+b\le|V(Z_0)|\).

Declare the queries in \(J\) disjoint from \(Z\) negative, all other
nonempty queries positive and empty queries negative. To realize this
transcript start with \(Z\) and add one arbitrary representative from each
unprocessed nonempty query outside \(J\). These queries avoid \(V\), so all
choices work and each input has size at most \(|Z_0|+k-|J|\le d-1\).
The remaining ground set is \(U=[n]\setminus V\). Any given point outside
\(Z\) can be avoided by every one of the arbitrary representatives, since
each such original query has at least two points. The intersection of
these feasible inputs is therefore contained in \(Z\).

If \(|U|\ge d\), apply~\eqref{eq:small} to all these inputs to obtain
\(|U|\le m+|Z_0|+b\). If \(|U|<d\) this follows from \(m\ge d-1\).
Adding \(|V|\) proves~\eqref{eq:refill}.
\end{proof}

\Needspace{13\baselineskip}
\subsection{A subfamily obtained by matching}

The next lemma is applied on a restricted universe. Its graph has queries
as vertices, in contrast to the incidence graph in Section~\ref{sec:last}.

\begin{lemma}\label{lem:odd}
Suppose that \(q\ge d\) first-round queries on \(U\), each of size at
least two, admit a successful continuation with \(m\ge d\) final queries,
where \(|U|>m\). There are \(1\le h\le q-d+1\), a family \(C\) of
\(2h-1\) query indices and a set \(D_C\subseteq U\) such that
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item \(|D_C|\le hT-1\), and each query in \(C\) meets \(D_C\) and has
at most one point outside it,
\item \(2h-2\) of these indices can be paired so that the two queries in
each pair share a point of \(D_C\).
\end{enumerate}
\end{lemma}
\begin{proof}
Take the all-positive transcript and a final singleton batch on \(D\),
padding it to exactly \(m\) distinct points. Let \(R=U\setminus D\),
which is nonempty. Keep the indices \(G\) of queries meeting \(R\) in at
most one point. Their traces on \(D\) are nonempty.

Meeting all these traces takes at least \(d\) points of \(D\).
Otherwise extend such a hitting set to a \((d-1)\)-set \(Y\subset D\).
The input \(Y\cup R\) is feasible, and deleting any one point of \(R\)
leaves it feasible. Indeed, every query missed by \(Y\) has at least
two points in \(R\). The singleton answers could certify at most the
\(d-1\) points of \(Y\) although \(|Y\cup R|\ge d\).

Make two indices of \(G\) adjacent if their traces on \(D\) intersect.
Let \(\nu\) be the maximum size of a matching in this graph. Taking one
common point for each matched pair and one point per unmatched vertex gives
\begin{equation}\label{eq:match}
                  |G|-\nu\ge d,\qquad \nu\le q-d.
\end{equation}
Repeatedly delete a vertex covered by every maximum matching of the
current graph, while such a vertex exists. Each deletion reduces the
matching number by exactly one, preserving the difference in~\eqref{eq:match}.

In the remaining graph every vertex is missed by some maximum matching.
Each connected component has odd order and a matching missing just one
vertex. We recall the short argument for this form of Gallai's lemma.
Relate two distinct vertices if no maximum matching misses both, and
relate each vertex to itself. Adjacent vertices are related. For transitivity
suppose \(x,y\) and \(y,z\) are related but a maximum matching \(M_0\)
misses \(x,z\). Take a maximum matching \(M_1\) missing \(y\).
The alternating path from \(y\) in the symmetric difference has equally
many edges of each matching, since otherwise one of the matchings could
be enlarged. Switching on that path in \(M_0\) exposes \(y\) while covering
at most one of \(x,z\), a contradiction. Thus each component has at most
one exposed vertex in any maximum matching. Since each vertex can be
exposed, parity gives the assertion.

\Needspace{5\baselineskip}
Write the remaining component orders as \(2h_i-1\). By invariance of
the difference in~\eqref{eq:match},
\(\sum_i h_i=|G|-\nu\ge d\) and \(h_i-1\le\nu\le q-d\).
The traces belonging to different components have disjoint unions in \(D\).
Since \(|D|=m<dT\), some component uses fewer than \(h_iT\) points of \(D\).
Take its indices as \(C\), the union of their traces as \(D_C\) and
\(h=h_i\). Its matching gives the required pairs.
\end{proof}

\subsection{The capacity bound}

First assume that \(k,m\ge d\) and the original batch has no singleton.
Suppose \(n>m+HT\). We construct a set of indices for
Lemma~\ref{lem:refill}. Temporarily set aside \(j\) queries whose union
has size at most \(jT\), initially \(j=0\). If \(j=H\), apply that lemma
with these indices and \(Z_0=\varnothing\) to obtain a contradiction.

For \(j<H\), restrict the universe by removing this union. There remain
\(q=k-j\ge d\) queries, and the restricted universe has more than
\(m+(H-j)T\) points. The strategy works there with the set-aside queries
answered negatively. Put \(H'=H-j=q-d+1\). If an empty query or singleton
has appeared, set it aside as well and repeat. Otherwise apply
Lemma~\ref{lem:odd}, writing \(b=2h-1\) for the number of indices selected.
If \(b<H'\), set aside all \(b\) indices and repeat. The newly removed union
has size at most \(hT-1+b\le bT\), since the difference is
\((h-1)(T-2)\ge0\).

\Needspace{8\baselineskip}
It remains to treat \(b\ge H'\). Put \(z=b-H'\), so \(0\le z\le h-1\).
Choose one common point from each of \(z\) pairs given by
Lemma~\ref{lem:odd}. If \(|D_C|\ge z\), extend the chosen set to a set
\(Z_0\subseteq D_C\) of exactly \(z\) points. At least \(2z\) selected
queries meet it. In the restricted universe the union \(V'\) of the
selected queries missing \(Z_0\) satisfies
\[
 |V'|+|Z_0|\le |D_C|+b-2z\le hT-1+b-2z
             =hT+2(H'-h)\le H'T.
\]
Here at most \(|D_C|-z\) points of \(D_C\) remain and each missed query
adds at most one outside point. If \(|D_C|<z\), take \(Z_0=D_C\).
Then \(V'=\varnothing\) and the same bound holds.

Now use the \emph{original} queries in Lemma~\ref{lem:refill}. Let \(J\)
consist of the \(j\) set-aside indices together with \(C\). We have
\[
               k-|J|+|Z_0|\le k-j-b+z=d-1 .
\]
The union in~\eqref{eq:refill} lies inside the previously removed points
together with \(V'\). Thus \(n\le m+jT+H'T=m+HT\), as required.
The temporary negative answers only served to find \(J\). The lemma is
free to construct its own transcript on the original instance.

To finish the upper bound, when \(k<d\) answer all nonempty first queries
positively. Picking one point per positive query gives a feasible input
of size at most \(k\). If \(n\ge d\), equation~\eqref{eq:small} gives
\(n\le m+k\). For \(k\ge d\) induct on \(k\). A singleton in the first
round can be answered negatively, removing one query and one point.
The right side of~\eqref{eq:cap} for \(k-1\), plus one, is at most the
right side for \(k\), since \(T\ge1\) and \(d\le k+m\).
With no singleton the case \(m\ge d\) was proved above. If \(m<d\)
and \(n>k+m\), again take all nonempty first queries positive and use
a final singleton batch. On the all-marked input, any unqueried point
can be deleted without changing any answer. Hence at most \(m<d\)
marks can be certified, a contradiction.

\subsection{Necessity of the equality condition}

Assume \(HT>k\) and \(m<(d-1)T\). Then \(k\ge d\), \(T\ge2\), \(m\ge d\)
and \(d\ge3\). We show \(n<m+HT\). If any first query is empty or a
singleton, deleting it and at most one point gives by~\eqref{eq:cap}
\[
          n\le 1+\max\{d-1,k-1+m,m+(H-1)T\}<m+HT .
\]

\Needspace{6\baselineskip}
If two first queries share a point \(x\), fix \(x\) as a mark.
Simulate these two queries for free and request \(d-1\) marks among
the other points. A successful original output provides at least
\(d-1\) such marks, and the two insufficiency decisions agree. Thus
\(n\le1+N_{d-1}(k-2,m)\).
The inequalities \(d(T-1)\le m<(d-1)T\) give
\(1+\lfloor m/(d-1)\rfloor=T\). The new \(H\) is \(H-1\).
Consequently~\eqref{eq:cap} bounds \(n\) by
\(1+\max\{d-2,k-2+m,m+(H-1)T\}<m+HT\).

The remaining queries are disjoint and each has size at least two.
Make the largest \(d-1\) of them positive and the rest negative.
One representative per positive query gives a feasible \((d-1)\)-set,
and any point can be avoided by such a choice. Equation~\eqref{eq:small}
therefore bounds the remaining universe by \(m\) if its size is at
least \(d\), and otherwise this bound is automatic.
Each of the \(H\) negative queries has size at most
\(\lfloor m/(d-1)\rfloor\le T-1\). Thus \(n\le m+H(T-1)<m+HT\).
Together with the initial constructions this proves Theorem~\ref{th:two}.

\Needspace{17\baselineskip}
\section{Further questions}\label{sec:end}

For \(d\ge2\), Theorem~\ref{th:two} determines the capacity for every
\(k\) as soon as \(m\ge(d-1)^2\). Indeed, this implies \(T\ge d-1\).
If \(T=d-1\), the assumed bound gives \(m\ge(d-1)T\). If \(T\ge d\),
then \(m\ge d(T-1)\ge(d-1)T\).

Below that threshold, strictness sometimes determines the capacity as
well. For \(d=3,k=5,m=3\) we have \(T=2\) and \(H=3\). Equality at
nine is impossible, and individual testing gives eight, so
\(N_3(5,3)=8\). More generally, when \(HT>k\) and \(m<(d-1)T\),
how large is the deficit \(m+HT-N_d(k,m)\)?

A different question concerns the error in the leading term for
fixed \(r\ge3,d\ge2\). The lower bound in~\eqref{eq:main} has a bounded
loss, whereas the subdivision argument uses logarithmically many extra
queries. Determining the second term for general \(r,d\) would distinguish
the intrinsic cost of finding several marks from the cost of this
particular list construction.

\section*{Formal verification}
\addcontentsline{toc}{section}{Formal verification}
The accompanying Lean 4.37.1 project in \texttt{anc/} uses the standard
library. Its entry points are listed below. All paths in the table are
relative to \texttt{anc/RoundSearch/}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & File and declaration\\
\midrule
Theorem~\ref{th:main}, including \(C=16\) & \texttt{Paper.lean}, \texttt{theorem1}\\
Limits and fixed-parameter errors & \texttt{Paper.lean}, \texttt{theorem1\_limits}, \texttt{theorem1\_fixed}\\
Varying rounds in Section~\ref{sec:cost} & \texttt{Varying.lean}, \texttt{varying\_limit}\\
Theorem~\ref{th:two} & \texttt{Paper.lean}, \texttt{theorem2}\\
Proposition~\ref{prop:path} and Corollary~\ref{cor:one}
 & \texttt{Paper.lean}, \texttt{proposition32}, \texttt{corollary33}\\
Equivalence with Boolean decision trees & \texttt{SemanticCheck.lean}, \texttt{same\_game}\\
\bottomrule
\end{tabular}
\end{center}

The formal strategy tree fixes a batch before it receives the answers.
Translation to and from a tree with Boolean replies preserves both the
output and the full sequence of batch sizes on each input.
The formal proofs sometimes use different arguments. In particular,
the list construction uses finite weighted counting and greedy selection,
and \texttt{Explicit16.lean} supplies a separate estimate for the constant.

\Needspace{15\baselineskip}
\paragraph{Interpreting the formal statements.}
The code expresses root inequalities by taking integer powers of
nonnegative quantities. Relative errors are tested against every
\(1/q\), \(q\) a positive integer. For logarithms it uses rational
upper bounds on right-endpoint sums of \(1/x\) over rational partitions
of \([d,n]\). The passage to real notation is justified here on paper.
For \(J\) equal subintervals the left and right
sums differ by
\[
       \frac{n-d}{J}\left(\frac1d-\frac1n\right)\longrightarrow0.
\]
The supremum of the right sums is therefore \(\log(n/d)\), and the
infimum of their rational upper bounds is the same number. Adding one
gives \(L\). For the varying-round criterion the code replaces \(p,L\)
by \(P,\ell+2\), where \(\ell=\ceil{\log_2(n/d)}\). This preserves the
little-\(o\) condition since \(p\le P\le2p\) and \(L\le\ell+2\le3L\).
Verification commands appear in \texttt{anc/Audit.lean}.

\paragraph{Use of generative AI.}
OpenAI GPT-6.3 Astra, used through Codex, carried out the vast majority of
the work. It proposed the weighted union argument, the subdivision strategy
and the two-round matching argument, developed the proofs, searched the
literature, checked examples, drafted the manuscript and wrote and tested
the Lean formalization. The human contributor helped frame the problem,
directed the investigation, selected the scope of this paper and checked
and understood parts of the work. The proofs in the text are independent of the
numerical checks.

\end{document}